\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[margin=28mm,top=25mm,bottom=27mm]{geometry}
\usepackage{microtype,booktabs,enumitem,needspace}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{24,69,111}
\usepackage[colorlinks=true,allcolors=inkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Recovering Real Arithmetic from Affine Orbit Transitions},pdfauthor={Etsuo Kato},
 pdfsubject={Mathematical logic and first-order definability},
 pdfkeywords={affine maps, first-order definability, real arithmetic, analytic sets, field generation}}
\setlist{itemsep=2pt,parsep=0pt,topsep=5pt,leftmargin=2em}
\setlist[enumerate]{label=(\arabic*)}
\newcounter{statement}[section]
\renewcommand{\thestatement}{\thesection.\arabic{statement}}
\newcommand{\statement}[3]{\par\addvspace{8pt}\Needspace{3\baselineskip}%
  \refstepcounter{statement}\label{#2}\noindent\textbf{#1~\thestatement#3.}\enspace}
\newcommand{\lead}[1]{\par\addvspace{6pt}\Needspace{2.5\baselineskip}\noindent\textbf{#1}\enspace}
\newcommand{\proofheading}[1]{\par\addvspace{4pt}\noindent\emph{#1}\enspace}
\newcommand{\proofmark}{\unskip\nobreak\hfill\quad\hbox{$\square$}}
\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\begin{center}
{\LARGE\bfseries Recovering Real Arithmetic from\\[3pt] Affine Orbit Transitions\par}
\vspace{11pt}
{\large Etsuo Kato\par}
\vspace{4pt}
2 January 2027
\end{center}
\begin{abstract}
Consider the real line with a single evaluation relation for all affine maps whose slopes lie in a set $A$ of nonzero reals containing $1$. All intercepts are allowed. With $0$ and $1$ marked, ordinary multiplication is first-order definable exactly when one rational expression in elements of $A$ has range $\mathbb R$. The same criterion governs order, even with parameters, and strict betweenness without marks. For analytic $A$ it reduces to $\mathbb Q(A)=\mathbb R$. We construct a generating set for which every finite list of expressions misses some real number. The corresponding marked structure is rigid, yet cannot define order. We also prove the criterion for full orbit tables with separate time and output sorts. With restricted intercepts, order can be definable while multiplication remains undefinable. For translations with displacements in $T$, equality of differences is definable exactly when there is a fixed $N$ such that every real is a sum of at most $N$ elements of $T-T$. For general affine families, a uniform bound on the word length of all translations suffices to define equality of differences. The dilations with ratios in $[1,2]$ together with the unit translation admit no such bound, yet define real arithmetic without marks.
\end{abstract}
{\small
\par}

\section{From rows to transformations}\label{sec:1}

Suppose $T_a:I\to X$ are bijections onto the same set. The equation
\[
T_a(t)=T_b(u)
\]
defines the evaluation $u=P_{a,b}(t)$ of $P_{a,b}=T_b^{-1}\circ T_a$. Thus transitions can be observed without fixing coordinates on $X$. On $I=\mathbb R$, rows $a+t$ give translations, while rows $at$ for $a>0$ give positive dilations. The rows $a^t$ for $a>1$ have common range $(0,\infty)$ and give the same dilations since $P_{a,b}(t)=(\log a/\log b)t$.

We study the following observation language. There is a point sort $V=\mathbb R$, a pure map sort $G$, and evaluation $E(g,x,y)$ meaning $g(x)=y$. The map sort lists distinct maps once. No group operation, coefficients, topology or order are given. If transitions are indexed by pairs, equality of their graphs defines a quotient giving this language. Results asserting definability transfer to the original table. Obstructions transfer only when additional structure on the indices and outputs does not break the symmetry. Section~\ref{sec:6} gives an exact transfer case.

Fix $1\in A\subseteq\mathbb R^\times$ and take
\[
G_A=\lbrace x\mapsto ax+b:a\in A,\quad b\in\mathbb R\rbrace.
\]
Write $\mathcal M_A$ for this structure and $\mathcal M_A^{01}$ for its expansion by the two point constants $0,1$. We require neither closure of $A$ nor separate access to the coefficients. If $A$ is a multiplicative subgroup, the maps do form a group. In general, composing two maps can leave the family.

The question concerns literal graphs on $V$, not just an abstract copy of a field. In a marked frame $(o,u)$ with $o\ne u$, the corresponding operations are transported by $t\mapsto o+(u-o)t$. Statements with marks $0,1$ use the standard frame. In continuous time the term \emph{unit shift} means $x\mapsto x+1$. It is not an order successor.

\subsection*{Related work}

Pillay, Scowcroft and Steinhorn~\cite{PSS1989} studied structures between the ordered additive group and the real field. Marker, Peterzil and Pillay~\cite{MPP1992} studied additive reducts of real closed fields. Abu Saleh and Peterzil~\cite{AbuSalehPeterzil} considered reducts containing the vector space structure, including cases where global order is unavailable. Here the given maps form a quantifiable family. After marking $0,1$, their slopes form a definable set of points, obtained by evaluating the maps fixing zero at one. This set may be arbitrary subject to our two restrictions. Naming every affine bijection separately still leaves order undefinable (Proposition~\ref{res:6.4}).

The full affine group acts sharply doubly transitively. Given two distinct points and two distinct prescribed images, exactly one affine bijection sends the points to those images in the specified order. Theorem~\ref{res:2.1} also treats families in which many such assignments are impossible.

A similar distinction between named maps and a variable base occurs for iterates~\cite{KatoNamed}. In ratio tables~\cite{KatoRatios}, outputs can be reused as inputs. Our orbit tables keep outputs separate, so comparison of outputs supplies the transitions. Neither comparison enters the proofs. The connection with analytic subrings arises in Section~\ref{sec:5}, where the theorem of Edgar and Miller~\cite{EdgarMiller} gives a sufficient condition in terms of Hausdorff dimension.

\section{The criterion}\label{sec:2}

A rational expression is a finite term built from variables, $0,1$, addition, subtraction, multiplication and division, evaluated only where all denominators are nonzero. Write $r[A]$ for its range on tuples from $A$ of the appropriate length. Constant expressions are allowed. Only $0$ and $1$ are primitive constants.

Unless explicitly allowed, parameters beyond the displayed marks are excluded. Parameters may come from either sort and each formula uses only finitely many.

\statement{Theorem}{res:2.1}{}The following conditions are equivalent.

\begin{enumerate}
\item Some rational expression $r$ satisfies $r[A]=\mathbb R$.
\item Finitely many ranges $r_i[A]$ cover $\mathbb R$.
\item Ordinary multiplication is definable in $\mathcal M_A^{01}$.
\item The usual strict order is definable in $\mathcal M_A^{01}$.
\item Ordinary multiplication is definable with parameters in $\mathcal M_A$.
\item The usual strict order is definable with parameters in $\mathcal M_A$.
\item Strict betweenness is definable without parameters in $\mathcal M_A$.
\end{enumerate}

Condition (2) says equivalently that expressions with at most $N$ nodes already cover the line for some fixed $N$. There are only finitely many such trees up to renaming variables. In contrast, $\mathbb Q(A)$ is the union over all expressions, a countable union with no prescribed bound.

\statement{Corollary}{res:2.2}{}If $A$ is analytic in the descriptive-set-theoretic sense (in particular if it is Borel), the conditions of Theorem~\ref{res:2.1} are equivalent to $\mathbb Q(A)=\mathbb R$.

\lead{Reduction of (2) to (1).}Discard empty ranges and use disjoint tuples of variables for the remaining expressions $r_1,\ldots,r_s$. The cover forces $A$ to contain distinct elements $a,b$. Introduce fresh variables $u_i,v_i$ and form
\[
R=\frac{\sum_{i=1}^s (u_i-v_i)r_i(\bar x_i)}
        {\sum_{i=1}^s (u_i-v_i)}.
\]
To realize a value of $r_j$, use a witnessing tuple for it and any admissible tuple for each other expression. Set $(u_j,v_j)=(a,b)$ and all other pairs to $(a,a)$. The denominator is $a-b$ and the quotient is the desired value. This proves (1), whose converse is immediate.\proofmark

Sections~\ref{sec:3} and~\ref{sec:4} prove the remaining equivalences. Section~\ref{sec:5} proves Corollary~\ref{res:2.2} and shows why arbitrary generating sets require a separate argument.

\section{Definable operations on differences}\label{sec:3}

\statement{Lemma}{res:3.1}{}In $\mathcal M_A$ the relation $\Delta(x,y,u,v)\iff y-x=v-u$ is definable. Marking just zero defines addition, and marking both zero and one defines the unit shift.

\proofheading{Proof.}A map is a translation exactly when it is the identity or has no fixed point. Indeed for $a\ne1$ the point $b/(1-a)$ is fixed. Quantify a translation taking $x$ to $y$ and $u$ to $v$. Every displacement is available because $1\in A$ and all intercepts occur. Use $\Delta(0,y,x,z)$ to express $z=x+y$, and then use $y=1$.\proofmark

Mark zero. Let $G_0$ consist of the maps fixing zero. Their evaluations are precisely the scalar maps for $a\in A$. The variable $g$ can be reused on several inputs, which allows a rational expression in its slope to be evaluated as an operator.

\statement{Lemma}{res:3.2}{}In $\mathcal M_A$ with just $0$ marked, for each rational expression $r$ there is a formula $F_r(\bar g,x,y)$, with $\bar g$ in $G_0$, saying that $r$ is defined at the slopes $\bar a$ of $\bar g$ and $y=r(\bar a)x$.

\proofheading{Proof.}Use evaluation for variables, the zero map and identity for constants, and pointwise addition and subtraction for sums and differences. Products are compositions. For a quotient $p/q$ use
\[
\exists w\,\exists v\,(F_q(\bar g,w,v)\land v\ne0)
\land
\exists z\,(F_p(\bar g,x,z)\land F_q(\bar g,y,z)).
\]
The first conjunct tests that the denominator is defined and nonzero. In that case its operator is bijective, and the second conjunct has exactly the required meaning. By induction an undefined subexpression gives the empty graph, even at input zero.\proofmark

\lead{Proof of (1) implying (3).}For the expression in (1) of arity $k$, use
\[
\exists\bar g\in G_0^k
\big(F_r(\bar g,1,x)\land F_r(\bar g,y,z)\big).
\]
The first evaluation forces the scalar to equal $x$. The second then says $z=xy$. Every $x$ has such witnesses by (1).\proofmark

\lead{Order and parameters.}Given multiplication, test whether $y-x$ is a nonzero square, using addition from Lemma~\ref{res:3.1}. This gives (3) implying (4) and (5) implying (6), since we may name zero in the latter case. Also (3) implies (5) and (4) implies (6).\proofmark

\lead{Equivalence of (4) and (7).}Every affine coordinate change with nonzero slope acts by conjugation on maps, preserving their slopes and permuting the intercepts. Replace $0,1$ in an order definition by distinct variables $o,u$. Transport by $t\mapsto o+(u-o)t$ gives either the usual order or its reverse. Quantify such a pair and test whether $x,y,z$ occur in this order or the reverse. This defines strict betweenness $B(x,y,z)$ independently of the frame.

Conversely, $\mathrm{Pos}(t)$ given by $t=1$ or $B(0,t,1)$ or $B(0,1,t)$ means $t>0$. Now $x<y$ holds exactly when $\mathrm{Pos}(y-x)$, using Lemma~\ref{res:3.1}.\proofmark

\section{Why order forces a finite cover}\label{sec:4}

If $\mathbb Q(A)$ is proper, a change of basis in the real structure obstructs order with the two marks. To handle arbitrary parameters and obtain uniformity, we pass to an elementary extension. Write $\mathcal M_{F,B}^{01}$ for the analogous evaluation structure over an ordered field $F$ with slopes $B$ and both marks.

\statement{Lemma}{res:4.1}{}Let $F$ be an ordered field, $1\in B\subseteq F^\times$, and $K=\mathbb Q(B)$. Every $K$-linear bijection $L:F\to F$ fixing $1$ induces an automorphism of $\mathcal M_{F,B}^{01}$.

\proofheading{Proof.}Act on points by $L$ and on maps by $(a,b)\mapsto(a,L(b))$. The latter is a permutation of $B\times F$, and $L(ax+b)=aL(x)+L(b)$. Both marks are fixed.\proofmark

\lead{Proof of (6) implying (2).}Suppose (2) fails. In the ordered field of reals with predicate $A$, consider the conditions on a new element $t$
\[
t\notin r[A]\qquad\text{for every rational expression }r.
\]
Each is first-order by quantifying the slope tuple and specifying the arithmetic and denominator conditions. Every finite list is realized by failure of (2). By compactness applied to the elementary diagram~\cite[Chapter 2]{Marker}, some elementary extension $(F,B)$ realizes all conditions. Thus $t\notin K=\mathbb Q(B)$.

Any alleged order definition translates into the ordered field with predicate by replacing each map variable by a pair $(a,b)$ with $a\in A$, equality by coordinate equality and evaluation by $y=ax+b$. Hence the sentence asserting agreement with field order transfers to $(F,B)$.

Include the point parameters $c_j$ and the coordinates of the map parameters $(a_j,b_j)$ as constants in the transfer. Let $W$ be the $K$-span of $1$, the $c_j$ and the $b_j$. All $a_j$ already belong to $K$.

We claim $[F:K]$ is infinite. Otherwise, since $F$ is real closed by elementarity, $F(i)$ with $i^2=-1$ would be algebraically closed and finite over $K$. Since $K$ is ordered, $i\notin K$ and $F(i)\ne K$. The Artin--Schreier theorem~\cite[Theorem 3.1]{Conrad} gives $[F(i):K]=2$. But $[F(i):F]=2$, forcing $F=K$ in contradiction to $t\notin K$.

Choose $w\in F\setminus W$. Extend a basis of $W$ together with $w$ to a $K$-basis of $F$. Negate $w$ and fix the remaining basis vectors. Lemma~\ref{res:4.1} gives an automorphism fixing all parameters and reversing the sign of $w$, contrary to the transferred definition. This completes Theorem~\ref{res:2.1}.\proofmark

\statement{Proposition}{res:4.2}{}Every definable point of $\mathcal M_A^{01}$ lies in $\mathbb Q(A)$. If each $a\in A$ is a definable point of this structure, the converse holds.

\proofheading{Proof.}For a point outside the field, the basis argument already works in $\mathbb R$. In the other direction select the finitely many required slope maps by their values at one and use Lemma~\ref{res:3.2}.\proofmark

For instance with $A=\mathbb R^\times$, even though all field operations are recovered, a parameter-free language with two constants has only countably many formulas. It cannot name every slope separately.

\section{Field generation and uniformity}\label{sec:5}

\lead{Proof of Corollary~\ref{res:2.2}.}Only sufficiency requires proof. If $\mathbb Q(A)=\mathbb R$, the countably many sets $r[A]$ cover $\mathbb R$. Each is analytic, since the domain is a finite power of $A$ intersected with the open domain of the expression and the evaluation is continuous there. Analytic sets have the Baire property~\cite[(21.6)]{Kechris}. By the Baire category theorem at least one range $C$ is nonmeager and hence comeager in some nonempty open interval $I$.

We give the short Piccard--Pettis argument~\cite[Theorem 9.9]{Kechris}. For all sufficiently small $h$, the open set $I\cap(I+h)$ is nonempty. Both $C$ and $C+h$ are comeager there, so they intersect. Thus $C-C$ contains a neighborhood of zero. Given any real $x$, choose $v\ne0$ small enough that $v,xv\in C-C$. Then $x=(xv)/v$ lies in the range of the single expression
\[
\frac{r(\bar a)-r(\bar b)}{r(\bar c)-r(\bar d)}
\]
on four independent tuples in $A$, where $r[A]=C$. This proves condition (1).\proofmark

\statement{Examples}{res:5.1}{}

\begin{itemize}
\item For $A=\lbrace 1\rbrace$ we have all translations. The marked structure recovers addition and unit shift, but neither order nor multiplication.
\item The same negative conclusions hold for any countable $A$, including the dense subgroup $\mathbb Q_{>0}$. Its generated field is countable.
\item If $A$ contains a nondegenerate interval, $(a-b)/(c-d)$ already suffices because the difference set contains a neighborhood of zero.
\item A set with empty interior also suffices. Take $A=1+C$ for the middle-thirds Cantor set $C$. The difference $C-C$ is $[-1,1]$. Indeed the intervals $(e+[-1,1])/3$ for $e=-2,0,2$ cover $[-1,1]$. Recursively choosing a digit yields a convergent series with digits $-2,0,2$, each a difference of allowed Cantor digits. Apply the preceding quotient formula.
\end{itemize}

\statement{Corollary}{res:5.2}{}If $A$ is analytic and has positive Hausdorff dimension, all conditions of Theorem~\ref{res:2.1} hold.

\proofheading{Proof.}The field $\mathbb Q(A)$ is analytic as a countable union of the analytic ranges above. It is a subring containing $A$, so its Hausdorff dimension is positive. By Edgar and Miller~\cite{EdgarMiller} it equals $\mathbb R$. Apply Corollary~\ref{res:2.2}.\proofmark

Uncountability alone does not suffice even for compact sets. Consider
\[
A=\left\lbrace 1+\sum_{n\ge1}\epsilon_n 2^{-2^n}:\epsilon_n\in\lbrace 0,1\rbrace\right\rbrace .
\]
The series converges uniformly in the digits and each term outweighs the subsequent tail, giving a continuous injection from Cantor space. For fixed $k$, the first $n$ digits in each coordinate cover $A^k$ by $2^{nk}$ boxes of diameter at most $2\sqrt{k}\,2^{-2^{n+1}}$. Thus $A^k$ has Hausdorff dimension zero. Each rational expression is locally Lipschitz on its open domain, which admits a countable cover by balls on which the expression is Lipschitz. Hence every range has dimension zero, as does their countable union $\mathbb Q(A)$. In particular $\mathbb Q(A)\ne\mathbb R$, so none of the conditions of Theorem~\ref{res:2.1} holds.

\subsection*{A generating set with no uniform bound}

\statement{Theorem}{res:5.3}{ (in ZFC)}There exists $1\in A\subseteq\mathbb R^\times$ with $\mathbb Q(A)=\mathbb R$ such that for every $k$ there is a real $y$ transcendental over $\mathbb Q(S)$ for every $S\subseteq A$ with $|S|\le k$. For this $A$, $\mathcal M_A^{01}$ is rigid, yet even with parameters it defines neither order nor multiplication.

\proofheading{Proof.}For $D\subseteq\mathbb R$ let $\operatorname{acl}(D)$ denote the reals algebraic over $\mathbb Q(D)$. For $y$ in this closure let $\ell_D(y)$ be the smallest size of a finite $S\subseteq D$ with $y\in\operatorname{acl}(S)$. We will enlarge $D$ while preserving all previously defined lengths.

Start with a countably infinite algebraically independent set partitioned into blocks $H_n$ of size $n+2$ for $n\ge0$. Put $A_0=\lbrace 1\rbrace\cup\bigcup_n H_n$ and $y_n=\sum_{h\in H_n}h$. Then $\ell_{A_0}(y_n)=n+2$. Indeed, if a support omitted $h\in H_n$, subtracting the remaining terms would make $h$ algebraic over all the other independent elements.

Well-order the reals as $(x_\beta)_{\beta<\mathfrak c}$, using the initial ordinal of the continuum. Take unions at limits. At stage $\beta$, write $D=A_\beta$ and $x=x_\beta$. If $x\in\mathbb Q(D)$ leave $D$ unchanged. Otherwise choose $m\ge1$ with $m+1\ge\ell_D(x)$ if $x\in\operatorname{acl}(D)$, and take $m=1$ if it is transcendental over $\mathbb Q(D)$. Choose $u_1,\ldots,u_m$ algebraically independent over $\mathbb Q(D\cup\lbrace x\rbrace)$. This is possible since $|D|\le\max(\aleph_0,|\beta|)<\mathfrak c$, and adjoining finitely many elements and taking algebraic closure still gives cardinality below $\mathfrak c$. Set
\[
e=x+\sum_{j=1}^m u_j,\qquad
H=\lbrace u_1,\ldots,u_m,e\rbrace,\qquad A_{\beta+1}=D\cup H.
\]
All elements of $H$ lie outside $D$ and are nonzero and distinct from one another, by independence and $x\ne0$. The new field contains $x=e-\sum_j u_j$.

To check preservation, recall that if a tuple $U$ is algebraically independent over $\mathbb Q(S,y)$ and $y\in\operatorname{acl}(S\cup U)$, then $y\in\operatorname{acl}(S)$. Otherwise $(y,U)$ would be algebraically independent over $\mathbb Q(S)$. Here and below a tuple in a union denotes its set of entries.

Let $y\in\operatorname{acl}(D)$ and suppose $y\in\operatorname{acl}(S\cup P)$ with $S\subseteq D$ finite and $P\subseteq H$. Every proper subset of $H$ is independent over $\mathbb Q(D,x,y)$. Indeed adjoining $y$ is algebraic over $\mathbb Q(D,x)$, and replacing any one $u_j$ by $e$ is an invertible affine change over that field. Thus for $P\ne H$ we have $y\in\operatorname{acl}(S)$.

If $P=H$, replace $e$ by $x$ in the generating set and remove the independent tuple of $u_j$ by the same observation. This gives $y\in\operatorname{acl}(S\cup\lbrace x\rbrace)$. If $x$ is transcendental over $\mathbb Q(D)$, it remains so over $\mathbb Q(D,y)$ and can also be removed. Otherwise replace $x$ by a minimal support in $D$. Transitivity of algebraicity gives
\[
\ell_D(y)\le |S|+\ell_D(x)\le |S|+m+1=|S\cup H|.
\]
In every case the new support has size at least $\ell_D(y)$. The opposite inequality for the minimum follows from inclusion.

Every finite support at a limit already occurred earlier. Consequently $A=\bigcup_{\beta<\mathfrak c} A_\beta$ generates $\mathbb R$ and $\ell_A(y_n)=n+2$ for every $n$. A rational expression in $k$ variables has values of length at most $k$. Theorem~\ref{res:2.1} now excludes order and multiplication.

Finally, an automorphism of $\mathcal M_A^{01}$ acts on points by an additive bijection $L$ fixing $1$ by Lemma~\ref{res:3.1}. The map fixing zero and taking $1$ to $a\in A$ is sent to the scalar map of slope $L(a)$. Thus $L(ax)=L(a)L(x)$ for every $x$. The scalars satisfying this identity form a subfield by additivity, composition and inversion of nonzero scalar maps. It contains $A$ and hence equals $\mathbb R$. Every real field automorphism preserves order by squares and fixes the dense rationals, so $L$ is the identity. Distinct maps have distinct graphs, which fixes the map sort as well.\proofmark

\statement{Remark}{res:5.4}{ (regularity and choice)}The sufficiency argument in Corollary~\ref{res:2.2} uses only the Baire property of each range $r[A]$. Thus some such range in Theorem~\ref{res:5.3} must lack the Baire property. In ZF with dependent choice, the same category argument still gives (1) from field generation whenever all sets of reals have the Baire property. By Shelah's relative consistency result~\cite{Shelah}, assuming ZF is consistent, the existence of a generating set without a finite cover is therefore unprovable in ZF with dependent choice. This observation concerns the cover itself and uses no compactness or basis argument. Likewise, if all projective sets have the Baire property, Corollary~\ref{res:2.2} extends to projective $A$, since every range is then projective.

\statement{Remark}{res:5.5}{ (rigidity)}In the structure of Theorem~\ref{res:5.3} the usual order is both definable in the underlying real field and invariant under every automorphism of the marked structure. These two tests do not suffice for definability here. For comparison, Madarász, Stannett and Székely~\cite[Theorem 4.2]{MadaraszEtAl} prove that they suffice for finitely field-definable coordinate geometries over the reals in dimension at least two. Our line has a separate map sort, and its slope predicate in this example cannot be defined in the real field even with parameters. Indeed, such a predicate would be semialgebraic and hence Borel, contradicting Corollary~\ref{res:2.2}.

\section{Frames, orbit tables and smaller languages}\label{sec:6}

\statement{Proposition}{res:6.1}{}In the all-intercepts structure the table records definability without parameters beyond the indicated marks. Each conditional entry holds exactly under Theorem~\ref{res:2.1}(1). All other entries are independent of $A$.

\begin{center}\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccccccc@{}}\toprule
Marks & $0$ & $1$ & $+$ & $x\mapsto x+1$ & $<$ & $\times$ & Strict betweenness \\
\midrule
None & No & No & No & No & No & No & Conditional \\
$0$ & Yes & No & Yes & No & No & No & Conditional \\
$0,1$ & Yes & Yes & Yes & Yes & Conditional & Conditional & Conditional \\
\bottomrule\end{tabular*}\end{center}

\proofheading{Proof.}Every affine coordinate change $x\mapsto cx+e$ with $c\ne0$ acts on the map sort by conjugation, preserving the slope and permuting the intercepts. Translations move the origin, and reflection about zero preserves zero while moving one and reversing direction. Addition would define its identity, multiplication its unit, and a unit shift fails to commute with reflection. The positive entries follow from Section~\ref{sec:3} and Theorem~\ref{res:2.1}. For the last column, (7) gives sufficiency with no marks. Conversely any definition with either or both marks gives a definition with both, hence defines order by the positivity test in Section~\ref{sec:3}.\proofmark

Even without marks the criterion yields the field operations \emph{relative to a variable frame}. Replace both constants in the defining formulas by $o,u$. Conjugation by $t\mapsto o+(u-o)t$ proves that the resulting product is
\[
o+\frac{(x-o)(y-o)}{u-o}.
\]

\statement{Proposition}{res:6.2}{ (full orbit tables)}Let the rows be the elements of $G_A$ once each, acting from time to a separate copy of the real line. Only the ternary table relation and time marks $0,1$ are given. On time, ordinary multiplication and order are each definable exactly under Theorem~\ref{res:2.1}(1). If $A$ is a multiplicative subgroup, the table and the transition evaluation structure define exactly the same relations on time for any choice of time marks.

\proofheading{Proof.}Write $A/A=\lbrace a/a':a,a'\in A\rbrace$ for the set of ratios. Transitions have slopes $a/a'$ and intercepts $(b-b')/a'$, so their family is $G_{A/A}$. Quantifying pairs of rows and comparing transition graphs for equality interprets $\mathcal M_{A/A}$ on time. Since $1\in A$, a covering expression for $A$ works on $A/A$ as well.

Conversely, the table can be simulated in $\mathcal M_A$ by using a separate copy of the point domain for outputs, the map sort for rows and evaluation for the table. This external identification fixes time and needs no definable choice of a row. Thus a definition on time transfers to $\mathcal M_A$, proving necessity by Theorem~\ref{res:2.1}. For a subgroup $A/A=A$, so the two translations of formulas give the final assertion.\proofmark

\statement{Proposition}{res:6.3}{ (dilations alone)}Let $\mathcal D$ be the evaluation structure for $x\mapsto ax$, $a>0$. In $\mathcal D$, zero is definable as the unique common fixed point of the dilations. With $1$ marked, multiplication restricted to positive arguments is definable, while ordinary addition, unit shift, order and full multiplication are not.

\proofheading{Proof.}The orbit of $1$ is the positive ray. A positive $x$ uniquely specifies the map taking $1$ to $x$ and applying it to $y$ gives $xy$. The point permutation $x\mapsto x^3$ accompanied by $a\mapsto a^3$ preserves evaluation and fixes $0$ and $1$ but violates addition and unit shift. Inversion on nonzero points, fixing zero and inverting slopes, violates order. Finally leave nonnegative points fixed and double negative points, fixing all maps. This commutes with positive dilations but violates $(-1)(-1)=1$.\proofmark

\statement{Proposition}{res:6.4}{ (separately named maps)}The point structure with $0,1$ and a unary function symbol for every real affine bijection defines neither order nor multiplication. It is a reduct, up to definitional expansion, of the real vector space with all points named.

\proofheading{Proof.}A proposed formula uses only finitely many maps. The field generated by their slopes and intercepts is countable. A basis reflection over this field fixing one and negating a point outside the field commutes with every map used. It violates order. It also violates multiplication, since it is additive and preservation of multiplication would preserve positivity by squares. This automorphism of the finite reduct suffices.\proofmark

\section{Restricted intercepts}\label{sec:7}

Suppose the available maps are exactly $x\mapsto ax+b$ with $(a,b)\in S\subseteq\mathbb R^\times\times\mathbb R$. Define
\[
D_S=\left\lbrace (b-b')/a:(a,b),(a,b')\in S\right\rbrace .
\]

\statement{Proposition}{res:7.1}{}If every real is a sum of at most $N$ elements of $D_S$ for a fixed $N$, then the evaluation structure defines $\Delta(x,y,u,v)$ without marks.

\proofheading{Proof.}For rows $g,h$, the equation $g(x)=h(y)$ defines $y=h^{-1}g(x)$. This transition is the identity or has no fixed point exactly when the slopes agree. In that case its displacement lies in $D_S$, and every element of $D_S$ occurs. For each $j$ from zero through $N$, quantify $j$ such row pairs and require the same sequence of transitions to carry $x$ to $y$ and $u$ to $v$. The empty sequence acts identically. The finite disjunction is equivalent to equality of displacements by the hypothesis.\proofmark

For example, with all nonzero slopes and just the intercepts $0,1$, the displacements include $0$ and every $1/a$, so $N=1$ suffices. More generally, once $\Delta$ is available, marking zero lets us normalize any row $g$ by subtracting $g(0)$. Thus a covering expression on the available slopes suffices for multiplication with both marks by Lemma~\ref{res:3.2}.

\statement{Example}{res:7.2}{ (order without multiplication)}Take
\[
S=(\lbrace 1\rbrace\times\mathbb R)\cup
  (\lbrace 2\rbrace\times(0,\infty)).
\]
Here $D_S=\mathbb R$, although the slopes generate only $\mathbb Q$. Order is definable even without marks. Indeed the fixed points of nonidentity rows form precisely $Z=(-\infty,0)$, since $2t+b=t$ gives $t=-b$. Every translation occurs, and each row of slope two has a fixed point and is distinct from the identity. Thus the fixed-point test in the proof of Lemma~\ref{res:3.1} singles out the translations in this family. For given $x,y$, the unique translation $g$ taking $x$ to $y$ satisfies $g(Z)=(-\infty,y-x)$. Consequently
\[
x<y\quad\Longleftrightarrow\quad Z\subsetneq g(Z).
\]
Both inclusion and properness are expressible using evaluation. The least point of $\mathbb R\setminus Z$ defines $0$. Proposition~\ref{res:7.1} with $N=1$ gives $\Delta$, so $\Delta(0,y,x,z)$ defines $z=x+y$.

Multiplication is undefinable even with parameters. In the ordered additive group, each row quantifier splits into two cases, with intercept $b$ arbitrary or positive, respectively. Evaluation becomes $y=x+b$ or $y=x+x+b$, and row equality compares the case and the intercept. Any parameters contribute only constants to these comparisons.

Thus every definable point relation is semilinear. To see this directly, write a Boolean combination of rational linear comparisons as a finite union of systems of equalities and strict inequalities. Eliminate an existential variable by substitution if an equality determines it. Otherwise require each lower bound to be strictly below each upper bound, which suffices by density and unboundedness. Iterate, using complements for universal quantifiers. Each resulting system describes a convex set.

The graph of squaring contains no nontrivial line segment and is infinite, so it cannot be such a finite union. Multiplication would define this graph by repeating an input.

\statement{Theorem}{res:7.3}{ (translation families)}Let $\varnothing\ne T\subseteq\mathbb R$ and take exactly the translations $x\mapsto x+t$ for $t\in T$. The following conditions are equivalent.

\begin{enumerate}
\item For some positive integer $N$, every real is a sum of at most $N$ elements of $T-T$.
\item The relation $\Delta$ is definable without marks.
\item The relation $\Delta$ is definable with finitely many point or map parameters.
\end{enumerate}

\proofheading{Proof.}Here $D_S=T-T$, so Proposition~\ref{res:7.1} gives (1) implying (2), and (2) implies (3). Suppose (1) fails. As in Section~\ref{sec:4}, compactness gives an elementary extension $(F,T^*)$ of the additive group with predicate $T$, containing an element outside every standard finite sum of differences from $T^*$. Since $0\in T^* - T^*$, the sumsets are nested. Any finite list of exclusions is realized already in the original group by failure of the largest bound. Hence the subgroup $\Lambda$ generated by $T^* - T^*$ is proper.

Let $J$ be the subgroup generated by $T^*$. Fix $t_0\in T^*$. Since $t-t_0\in \Lambda$ for each $t\in T^*$, we have $J=\Lambda+\mathbb Zt_0$. If $J=F$, the nonzero divisible group $F/\Lambda$ would be cyclic, which is impossible. Thus $F/J$ is also nonzero and divisible, hence infinite. This step allows $0\notin T$.

A proposed definition transfers to the extension by identifying rows with their displacements and writing $\Delta$ as an additive equation. Choose a coset $C=x+J$ avoiding all point parameters. If $J\ne\lbrace 0\rbrace$, fix $0\ne h\in J$ and translate just $C$ by $h$, fixing every other point and every row. This permutation commutes with every available translation because each preserves every coset. Choose $d\notin J$. The relation
\[
\Delta(x-d,x,x,x+d)
\]
holds, but both endpoints are fixed while the middle point moves. The two differences become $d+h$ and $d-h$, which are distinct since $F$ is torsion-free. If $J=\lbrace 0\rbrace$, only the identity row is present. Interchanging $x$ with a fresh point outside the parameters and the three displayed points likewise destroys the relation for any chosen $d\ne0$. Both cases contradict (3).\proofmark

For instance, $T=[0,1]$ generates the whole additive group, but differences of at most $N$ pairs sum only to $[-N,N]$. Thus even with parameters this family cannot define $\Delta$.

\lead{Comparison with discrete time.}For shifted rows of an injective sequence on the nonnegative integers, with offsets $U$ containing zero and a positive integer and $d=\gcd U$, Kato~\cite[bounded differences theorem]{KatoTable} characterizes definability of order along residue chains by a uniform bound on the number of summands from $U-U$ needed to cover $d\mathbb Z$. Both arguments use compactness and automorphisms acting on cosets. In the discrete proof, exchanging cosets requires a gap argument to respect the endpoint of time. On the real line, divisibility allows us to move a single coset even if the identity row is absent. The target here is equality of differences. For example, when every translation is available, reflection acts by conjugation on the rows and reverses order while preserving $\Delta$.

\lead{Word metric.}Condition (1) of Theorem~\ref{res:7.3} says that $T-T$ generates $(\mathbb R,+)$ and the associated word metric has finite diameter. Indeed the distance from $x$ to $y$ is the least number of summands from the symmetric set $T-T$ needed to express $y-x$, with the empty sum allowed. For arithmetic diameter on the integers see Nathanson~\cite{Nathanson}.

\Needspace{7\baselineskip}\subsection*{Compositions of bounded length}

\statement{Proposition}{res:7.4}{}Suppose there is a fixed $k$ such that each translation of $\mathbb R$ is a composition of at most $k$ available rows or their inverses. Then $\Delta$ is definable without marks.

\proofheading{Proof.}For each length $j\le k$ and each sign pattern in $\lbrace 1,-1\rbrace^j$, quantify a tuple of $j$ rows. Its word $w$ has a definable graph, obtained by quantifying intermediate points and reversing the two point arguments of evaluation for each inverse. The empty word acts identically. Since $w$ is affine and bijective, it is a translation exactly when it is the identity or has no fixed point. Both tests use only this graph.

Take the finite disjunction over lengths and sign patterns, requiring the same tuple to pass the translation test and to satisfy $w(x)=y$ and $w(u)=v$. This implies $y-x=v-u$. Conversely, if the differences agree, the hypothesis represents the translation by their common value.\proofmark

The words in Proposition~\ref{res:7.1} are products of at most $N$ pairs $h^{-1}g$, so Proposition~\ref{res:7.1} is a special case with $k=2N$. The next example shows why arbitrary words matter.

\statement{Example}{res:7.5}{ (positive dilations and one shift)}Add the single row $\tau(x)=x+1$ to the family $g_a(x)=ax$ for all $a>0$ in Proposition~\ref{res:6.3}. Then $D_S=\lbrace -1,0,1\rbrace$, since only slope one has two intercepts. No fixed number of summands from $D_S$ covers the line. Yet
\[
(g_a^{-1}\circ\tau^{\pm 1}\circ g_a)(x)=x\pm 1/a.
\]
These words and the identity realize all translations with $k=3$. Proposition~\ref{res:7.4} therefore defines $\Delta$ without marks.

The unique row without a fixed point is $\tau$. All other rows have exactly one common fixed point, namely $0$, and $\tau(0)=1$. We have thus defined both marks, and $\Delta$ gives addition. For every real $x$ choose two dilations $g_a,g_b$ with $g_a(1)-g_b(1)=x$, possible since every real is a difference of two positive reals. The same pair gives $g_a(y)-g_b(y)=xy$. In the evaluation language the product graph is therefore
\[
\exists g,h\in G_0\quad
\bigl(g(1)-h(1)=x\ \land\ g(y)-h(y)=z\bigr),
\qquad G_0=\lbrace g:g(0)=0\rbrace .
\]
The restriction to $G_0$ excludes $\tau$. Nonzero squares define positivity and hence order. No row or point needs to be named.

\statement{Example}{res:7.6}{ (bounded dilation ratios and one shift)}Keep $\tau(x)=x+1$ and restrict the other rows to $g_a(x)=ax$ for $1\le a\le 2$. This family defines $\Delta$, addition, multiplication and order without marks, although no fixed word length suffices to represent every translation.

\proofheading{Word length.}Each row and its inverse send $v$ to a point of absolute value at most $2|v|+1$. Induction from the empty word gives $|w(0)|\le 2^k-1$ for every word of length at most $k$. In particular no such word can translate by $2^k$.

\proofheading{Small translations.}As in Example~\ref{res:7.5}, $\tau$ is the unique row without a fixed point, the remaining rows have the unique common fixed point $0$, and $1=\tau(0)$. Write $G_0$ for the rows fixing zero. For $g,h\in G_0$ form the word
\[
w_{g,h}=g^{-1}\circ\tau\circ g\circ h^{-1}\circ\tau^{-1}\circ h.
\]
For $g=g_a$ and $h=g_b$ its displacement is $1/a-1/b$. Since the reciprocals range over $[1/2,1]$, these displacements fill $I=[-1/2,1/2]$. Thus
\[
R_I(t,u,v)\ \Longleftrightarrow\
\exists g,h\in G_0\quad
\bigl(w_{g,h}(0)=t\ \land\ w_{g,h}(u)=v\bigr)
\]
means exactly $t\in I$ and $v=u+t$. The formula uses only evaluation, with inverse steps expressed by reversing arguments. In particular it presupposes neither addition nor order.

\proofheading{Global addition.}Define $\operatorname{Add}(x,y,z)$ by the existence of a nonidentity row $g\in G_0$ and points $p,q,r$ satisfying
\[
R_I(p,x,g(x))\land R_I(q,y,g(y))\land R_I(r,z,g(z))\land R_I(p,q,r).
\]
For $g=g_s$ the first three conjuncts force
\[
(p,q,r)=(s-1)(x,y,z).
\]
The last conjunct gives $r=p+q$. Since $s\ne 1$, it follows that $z=x+y$. Conversely, if $z=x+y$, choose
\[
s=1+\frac{1}{2(1+\max\lbrace |x|,|y|,|z|\rbrace)}.
\]
Then $1<s\le 3/2$ and each of the three displacements has absolute value less than $1/2$, so the same row witnesses the formula at all three inputs. The formula quantifies the row and does not need to compute $s$. Addition now defines $\Delta$ by $y+u=v+x$.

\proofheading{Multiplication and order.}Quantify four rows $g_1,h_1,g_2,h_2\in G_0$. Using the addition just defined, write
\[
\phi(t)=g_1(t)-h_1(t),\qquad
\psi(t)=g_2(t)-h_2(t).
\]
Require
\[
\psi(1)\ne 0,\qquad \phi(1)=\psi(x),\qquad \phi(y)=\psi(z).
\]
Since $\phi$ and $\psi$ are scalar maps, these conditions give $\psi(1)z=\phi(1)y=\psi(1)xy$, hence $z=xy$. Conversely, for any $x$ choose $c\ne0$ with $c,cx\in[-1,1]$. Both numbers are differences of elements of $[1,2]$, so we can realize $\psi(1)=c$ and $\phi(1)=cx$. These rows witness the conditions whenever $z=xy$. Order follows by testing whether a difference is a nonzero square.

Here the ratio $a$ is bounded, but the input $t$ in $g_a(t)=at$ ranges over the entire real line. Pillay, Scowcroft and Steinhorn~\cite[Theorem 2.1 and Corollary 2.2]{PSS1989} showed that adjoining multiplication on $[-1,1]^2$ to the ordered additive group does not define full multiplication. The formulation in Marker, Peterzil and Pillay~\cite[Theorem 1.1]{MPP1992} allows all scalar maps and an arbitrary bounded semialgebraic predicate. The evaluation graph in this example is unbounded in both the input and output coordinates.

\lead{Further questions.}Examples~\ref{res:7.5} and~\ref{res:7.6} show successively that neither the bounded sum condition of Proposition~\ref{res:7.1} nor the bounded word length condition of Proposition~\ref{res:7.4} is necessary in general. Which affine families $S$ define $\Delta$ without parameters? On proper intervals a nontranslation can lose its fixed point upon restriction. The argument above leaves open how to recognize translations for such partial transitions.

\phantomsection
\section*{AI assistance}\addcontentsline{toc}{section}{AI assistance}

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used throughout the initial research, proof development and verification, literature review, drafting and revision. Codex was used to edit the manuscript, prepare and check the \LaTeX{} source and PDF, and verify references. ChatGPT checked the proposed arguments, gave the direct algebraic reduction to a single expression, modified the initialization in Theorem~\ref{res:5.3}, developed the unmarked order test in Example~\ref{res:7.2} and extended Theorem~\ref{res:7.3} to arbitrary nonempty displacement sets and finitely many parameters. It verified the bounded-ratio construction in Example~\ref{res:7.6} and supplied the explicit product test there. It also checked the comparison with restricted multiplication against the cited sources.

Claude Opus 5.6 provided AI review of successive drafts and checked the formatting and consistency of the Markdown, \LaTeX{} and PDF files. Its proposals included the construction underlying Theorem~\ref{res:5.3}, the parameter argument, the reduction to one expression, the extensions to orbit tables and restricted intercepts, the comparisons in Remarks~\ref{res:5.4} and~\ref{res:5.5}, the order example and the converse for translation families containing the identity. It also suggested the comparison with discrete time, Proposition~\ref{res:7.4}, Example~\ref{res:7.5} and the counterexample in Example~\ref{res:7.6}, including the recovery of addition from small displacements. Gemini 3.1 Pro provided AI review of proofs, literature and exposition.
\end{document}